\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{mathtools,amssymb,amsthm}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{hyperref}
\hypersetup{
  hidelinks,
  pdftitle={The exact planar reverse Littlewood-Offord probability at radius one}
}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\disk}{D}
\newcommand{\circleunit}{S^1}
\newcommand{\signs}{\{-1,1\}}
\newcommand{\Prob}{\mathbb{P}}
\DeclarePairedDelimiter{\norm}{\lVert}{\rVert}
\DeclareMathOperator{\dist}{dist}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}

\title{The exact planar reverse Littlewood-Offord probability at radius one}
\author{Mulong Li\thanks{University of Science and Technology of China.
Email: \texttt{liml@mail.ustc.edu.cn}}}
\date{}

\begin{document}

\maketitle

\begin{abstract}
For an indexed family of \(n\) unit vectors in the Euclidean plane,
consider the probability that a uniformly random signed sum lies in
the closed unit disk. We prove that its minimum is
\(2^{-(n+3)/2}\) for every odd \(n\ge5\), or equivalently that the
minimum number of such signings is \(2^{(n-3)/2}\).
The minimum is attained by rational unit vectors for which no signed
sum lies on the unit circle. In particular, the exponential rate of
the minimum probability along odd \(n\) is \(1/\sqrt2\).
For the lower bound, we leave one direction unpaired and choose a
consecutive pairing that minimizes the total paired arc length on
the projective circle. The resulting geometric bounds, combined
with a monotone matching on the sign cube, show that at least half
of the paired signings admit a completion by the unpaired vector.
An integer construction and a quantitative rational parametrization
give equality.
\end{abstract}

\section{Introduction}\label{sec:introduction}

Let
\(
  \disk=\{x\in\R^2:\norm{x}_2\le1\}\), \(\circleunit=\partial\disk.
\)
For an indexed family \(V=(v_1,\ldots,v_n)\in(\circleunit)^n\),
define
\begin{equation*}
% \label{eq:count}
  G(V)=\#\left\{\varepsilon\in\signs^n:
             \norm*{\sum_{i=1}^n\varepsilon_iv_i}_2\le1\right\},
  \qquad
  p_n(1)=2^{-n}\min_{V\in(\circleunit)^n}G(V).
\end{equation*}
Thus \(2^{-n}G(V)\) is the probability of a signed sum in \(\disk\)
under independent uniform signs. We count signings of the indexed
family separately even when vectors or signed sums coincide.
The minimum exists because \(G\) takes values in a finite set
of integers.

The reverse Littlewood-Offord problem asks how small such a
probability can be. Erd\H{o}s~\cite{Erdos1945} proposed a lower
bound of order \(1/n\) at radius one.
The conjecture fails for even \(n\), and
He, Ju\v{s}kevi\v{c}ius, Narayanan, and
Spiro~\cite[Conjecture~4.1]{HeJuskeviciusNarayananSpiro2024}
proposed it for odd \(n\).
Hollom, Portier, and Souza~\cite[Theorems~1.6 and~1.7]{HollomPortierSouza2026}
disproved this version by constructing families with probability
\(O(n^{-3/2})\), and proved the universal lower bound
\((0.528)^n/8\) for odd \(n\).
Hollom and Sorkin~\cite[Theorem~1.4]{HollomSorkin2026}
subsequently gave families with probability exactly
\(2^{-(n-1)/2}\). These results left a gap between the exponential
bases in the universal lower bound and the construction.

We determine the exact minimum for every odd \(n\ge5\).

\begin{theorem}\label{thm:main}
For every odd \(n=2m+1\ge5\),
\[
  \min_{V\in(\circleunit)^n}G(V)=2^{m-1},
  \qquad
  p_n(1)=2^{-(n+3)/2}.
\]
The minimum is attained by rational unit vectors for which no
signed sum lies on \(\partial\disk\).
\end{theorem}

In particular, \(\lim_{\substack{n\to\infty\\ n\ {\rm odd}}}p_n(1)^{1/n}
  =2^{-1/2},\)
answering Hollom and Sorkin's question about the existence and value
of this exponential rate~\cite[Question~6.2]{HollomSorkin2026}.
For completeness, the remaining values are \(p_1(1)=1\),
\(p_3(1)=1/4\), and \(p_n(1)=0\) for positive even \(n\);
we prove them at the end of Section~\ref{sec:sharpness}.

The existence of at least one short signing is a vector-balancing
problem. Swanepoel~\cite[Theorem~A]{Swanepoel2000} proved that every
odd family of unit vectors in a normed plane has a signed sum in
the unit ball. Theorem~\ref{thm:main} gives the exact minimum count
for the Euclidean plane.

\medskip
\noindent\textbf{Proof overview.}
Pairing nearby directions is a useful ingredient in planar
small-ball estimates~\cite{HeJuskeviciusNarayananSpiro2024,HollomPortierSouza2026}.
For radius one, a bound on the length of a paired sum alone does
not ensure that adding either sign of a remaining unit vector
places the sum in the disk. Our pairing is chosen to control this
completion step.

We leave one direction unpaired, call it the anchor, and pair the
other directions consecutively on the projective circle, which
identifies each direction with its negative.
We assign opposite signs within every pair, so each pair contributes
one of the two signs of the chord joining its vectors.
Among all possible anchors, we minimize the total length of the
paired arcs. We represent the directions on a semicircle starting
at the anchor. Comparing the chosen anchor with other choices bounds
the paired length in every interval starting at either end of this
semicircle.
In Section~\ref{sec:geometry}, these bounds have two consequences:
all paired sums lie within distance one of the segment joining
the two anchor signs, and changing selected chord signs from
\(-1\) to \(+1\) gives a controlled horizontal displacement when
those chords have vertical components of the same sign.

In Section~\ref{sec:counting}, we partition the chord indices
according to the sign of their vertical component.
Within each class, a monotone matching pairs sign choices whose
vertical weighted sums straddle zero.
Taking one matched pair from each class gives four combinations.
The geometric displacement bounds and convexity of the function
describing the horizontal gap between the unit disks centered at
the two anchor signs imply that at least two of these combinations can be
completed by an anchor sign. These blocks partition the paired
signings. Thus at least \(2^{m-1}\) of the \(2^m\) paired choices
have a completion, giving that many distinct signings of the
original family.

For equality, Section~\ref{sec:sharpness} constructs integer parameters
that determine the signs of all relevant norm comparisons under a
rational parametrization of the unit circle.
A five-vector initial configuration has one successful signing
with total sign one, meaning \(\sum_i\varepsilon_i=1\).
Appending a repeated pair at a sufficiently
larger scale doubles this count and creates no additional
successful signings. This extends the separated-scale pair
construction of Hollom and Sorkin~\cite{HollomSorkin2026}
with a different initial configuration and explicit error control.

Section~\ref{sec:preliminaries} fixes notation and records the
combinatorial tools used in the counting argument.

\subsection{Lean formalization}
Theorem~\ref{thm:main} is formalized in Lean without any unproven assumptions.
The code and a detailed description of the formalization are available at
\url{https://github.com/liml0324/ReverseLittlewoodOffordLean}.

\section{Preliminaries}\label{sec:preliminaries}

We first record conventions for planar directions and signed sums,
then recall two finite combinatorial results used in
Section~\ref{sec:counting}.

\subsection{Notation and planar directions}

All vector norms and inner products are Euclidean. We use the
notation \(\disk,\circleunit,G(V)\), and \(p_n(1)\) from
Section~\ref{sec:introduction}. A rational unit vector is an element
of \(\circleunit\cap\mathbb{Q}^2\).
For points \(x,y\in\R^2\), the notation \([x,y]\) denotes the
closed line segment joining them. We write \(\dist(x,A)\) for the
Euclidean distance from a point \(x\) to a nonempty set \(A\), in
either \(\R\) or \(\R^2\), and put \(r_+=\max\{r,0\}\) for
\(r\in\R\). Vertical bars denote finite-set cardinality or the
length of a measurable subset of \(\R\), according to context.

The count \(G(V)\) is invariant under reindexing, negating individual
vectors, and applying a common rotation about the origin.
To see this, let \(\rho\) be a permutation of \(\{1,\ldots,n\}\),
let \(\delta_1,\ldots,\delta_n\in\signs\), and let \(T\) be
such a rotation. Set \(V'=(v'_1,\ldots,v'_n)\), where
\(v'_i=\delta_iT(v_{\rho(i)})\). Then
\[
  \sum_i\varepsilon_i v'_i
  =T\left(\sum_j\eta_jv_j\right),
  \qquad \eta_{\rho(i)}=\delta_i\varepsilon_i.
\]
The map \(\varepsilon\mapsto\eta\) is a bijection of indexed
signings, and \(T\) preserves norms. Hence \(G(V')=G(V)\).

Write \(v(\theta)=(\cos\theta,\sin\theta)\).
Since \(v(\theta+\pi)=-v(\theta)\), directions modulo sign form
the projective circle \(\R/\pi\Z\).
We always retain the labels of the input vectors, so a repeated
direction represents several labeled points of this circle.
The preceding invariances allow us to choose representatives of
these directions and rotate them without changing \(G(V)\).

\subsection{Sign cubes and finite matchings}

For an integer \(k\ge0\), give the sign cube \(\signs^k\) the uniform
probability measure, so \(\Prob(C)=2^{-k}|C|\) for
\(C\subseteq\signs^k\).
We order the cube coordinatewise, using \(-1<1\):
\(\sigma\le\tau\) means \(\sigma_i\le\tau_i\) for every
coordinate \(i\).
A set \(C\subseteq\signs^k\) is \emph{increasing} if
\(\sigma\in C\) and \(\sigma\le\tau\) imply \(\tau\in C\).
The \emph{upward closure} of a set \(S\) consists of all
\(\tau\) for which \(\sigma\le\tau\) for some \(\sigma\in S\).

\begin{lemma}[Harris's inequality~\cite{Harris1960}]\label{lem:harris}
Let \(k\ge0\). For increasing sets \(C_1,C_2\subseteq\signs^k\),
\[
  \Prob(C_1\cap C_2)\ge\Prob(C_1)\Prob(C_2).
\]
\end{lemma}

% \begin{proof}
% We induct on \(k\). For \(k=0\), the cube has a single element
% and the assertion holds with equality.
% For \(k\ge1\), condition on the last coordinate and let
% \(c_i^-\) and \(c_i^+\) be the conditional probabilities of
% \(C_i\), for \(i\in\{1,2\}\).
% Conditioning gives increasing sets in the remaining coordinates,
% and \(c_i^-\le c_i^+\).
% By induction,
% \[
%   \Prob(C_1\cap C_2)
%   \ge\frac{c_1^-c_2^-+c_1^+c_2^+}{2}.
% \]
% Subtracting \(\Prob(C_1)\Prob(C_2)\) from the right side gives
% \[
%   \frac14(c_1^+-c_1^-)(c_2^+-c_2^-)\ge0,
% \]
% which proves the claim.
% \end{proof}

We also use the following form of Hall's theorem.
In a finite bipartite graph with parts \(X,Y\), let
\(N(S)\subseteq Y\) denote the set of vertices adjacent to at
least one vertex of \(S\subseteq X\).
A \emph{perfect matching} is a collection of pairwise disjoint
edges meeting every vertex.

\begin{theorem}[Hall's theorem~\cite{Hall1935}]\label{thm:hall}
A finite bipartite graph with parts \(X,Y\) of equal size has a
perfect matching if
\[
  |N(S)|\ge|S|\qquad\text{for every }S\subseteq X.
\]
\end{theorem}

\section{Geometric properties of a minimum-cost pairing}\label{sec:geometry}

Throughout this section, let \(n=2m+1\) with \(m\ge1\).
We select one vector to remain unpaired and give opposite signs to the
vectors in each of the remaining pairs. The choice of the unpaired
direction will control both the possible paired sums and the displacement
caused by changing a subfamily of chord signs from \(-1\) to \(+1\).

Using the invariances from Section~\ref{sec:preliminaries}, we view
the directions as labeled points of the projective circle
\(\R/\pi\Z\).
Fix a cyclic order by listing representatives in \([0,\pi)\), breaking
ties arbitrarily, and including the closing gap to the first
representative plus \(\pi\). In particular, this convention determines
the gaps even when all directions coincide.

For each choice of a labeled point as an \emph{anchor}, pair the other
\(2m\) points consecutively, starting immediately after the anchor in
the cyclic order. The \emph{cost} is the sum of the lengths of the
cyclic arcs used by these \(m\) pairs. Choose an anchor of minimum cost.
After a rotation and choices of signs for the representatives, write
\[
  u=v(0)=(1,0),
\]
where \(u\) is the anchor and the remaining vectors have ordered angles
\[
  0=\theta_0\le\theta_1\le\cdots\le\theta_{2m}
  \le\theta_{2m+1}=\pi.
\]
The last angle is a copy of the anchor axis, rather than an additional
vector. The paired intervals and their union are
\[
  I_j=[\theta_{2j-1},\theta_{2j}]
  \quad(1\le j\le m),\qquad
  E=\bigcup_{j=1}^m I_j.
\]
\begin{lemma}[Length and weighted integral bounds]\label{lem:prefix}
For every \(0\le s\le\pi\),
\begin{equation}\label{eq:prefix}
  |E\cap[0,s]|\le\frac{s}{2},
  \qquad
  |E\cap[\pi-s,\pi]|\le\frac{s}{2}.
\end{equation}
Consequently, if \(k:[0,s]\to[0,\infty)\) is a nonincreasing
\(C^1\) function, then
\begin{equation}\label{eq:kernel}
  \int_{E\cap[0,s]}k(\theta)\,d\theta
  \le\frac12\int_0^s k(\theta)\,d\theta.
\end{equation}
The same inequality holds with \(E\) replaced by its reflection
\(\pi-E=\{\pi-\theta:\theta\in E\}\).
\end{lemma}

\begin{proof}
Let
\[
  g_i=\theta_{2i}-\theta_{2i-1}\quad(1\le i\le m),
  \qquad
  e_i=\theta_{2i+1}-\theta_{2i}\quad(0\le i\le m)
\]
be the lengths of the paired arcs and the intervening gaps.
Move the anchor from \(\theta_0\) to \(\theta_{2j}\).
The pairs indexed \(j+1,\ldots,m\) remain unchanged, whereas
the other pairs now join
\((0,1),(2,3),\ldots,(2j-2,2j-1)\), interpreted cyclically.
Minimality of the original cost gives
\[
  \sum_{i=1}^j g_i\le\sum_{i=0}^{j-1}e_i
  \qquad(1\le j\le m).
\]
Since \(\theta_{2j}\) is the sum of these two quantities, this proves
the first inequality in~\eqref{eq:prefix} at \(s=\theta_{2j}\).
The function \(2|E\cap[0,s]|-s\) starts at zero, increases on
each paired interval, and decreases on each gap. Its value at the
right endpoint of every paired interval is nonpositive, so the
inequality holds for every \(s\).

For each possible anchor, reversing the cyclic order preserves its
pairs and their arc lengths. The chosen anchor is therefore also
optimal in the reversed order. Applying the preceding argument in
that order proves the second inequality in~\eqref{eq:prefix}.
This reasoning permits ties and intervals of length zero.

To prove~\eqref{eq:kernel}, set \(F(t)=|E\cap[0,t]|\).
The function \(F\) is absolutely continuous, and integration by parts
yields
\begin{align*}
  \int_{E\cap[0,s]}k(\theta)\,d\theta
  &=k(s)F(s)+\int_0^s(-k'(t))F(t)\,dt\\
  &\le\frac12\left(sk(s)+\int_0^s(-k'(t))t\,dt\right)
   =\frac12\int_0^s k(t)\,dt.
\end{align*}
The reflected statement follows from the suffix bound
in~\eqref{eq:prefix}.
\end{proof}

The contribution of the \(j\)-th pair, when its two vectors receive
opposite signs, is a signed copy of the chord
\begin{equation}\label{eq:chords}
  d_j=v(\theta_{2j})-v(\theta_{2j-1})
     =\int_{I_j}(-\sin\theta,\cos\theta)\,d\theta.
\end{equation}
For a \emph{paired signing} \(\sigma\in\signs^m\), write
\[
  R(\sigma)=\sum_{j=1}^m\sigma_jd_j=(-A,B).
\]
We call \(\sigma\) \emph{admissible} if one of the two choices of
anchor sign completes the sum into the disk:
\[
  R(\sigma)+u\in\disk
  \quad\text{or}\quad R(\sigma)-u\in\disk.
\]
Define
\begin{equation}\label{eq:f}
  f(b)=1-\sqrt{1-b^2}\qquad(-1\le b\le1).
\end{equation}
By definition, \(f\) is even and \(f(0)=0\). For \(|b|<1\),
\(f''(b)=(1-b^2)^{-3/2}>0\), so \(f\) is convex on \((-1,1)\).
Continuity extends convexity to \([-1,1]\). Since \(f\) is even and
convex, it is nondecreasing on \([0,1]\).

\begin{lemma}[Location and completion of paired sums]\label{lem:location}
Every paired sum lies within Euclidean distance one of the segment
\([-u,u]\). In particular, if \(R(\sigma)=(-A,B)\), then
\begin{equation}\label{eq:location}
  |B|\le1,\qquad |A|\le1+\sqrt{1-B^2},
\end{equation}
and
\begin{equation}\label{eq:admissible}
  \sigma\text{ is admissible}
  \quad\Longleftrightarrow\quad |A|\ge f(B).
\end{equation}
\end{lemma}

\begin{proof}
Apply~\eqref{eq:kernel} on \([0,\pi/2]\) with
\(k(\theta)=\cos\theta\), and apply its reflected version to the
other half of the interval. This gives
\[
  \int_E|\cos\theta|\,d\theta\le1.
\]
For any unit vector \(w=(-\sin\gamma,\cos\gamma)\),
equation~\eqref{eq:chords} implies
\begin{align}
  w\cdot R(\sigma)
  &\le\int_E|\cos(\theta-\gamma)|\,d\theta\nonumber\\
  &\le1+\int_0^\pi
      \bigl(|\cos(\theta-\gamma)|-|\cos\theta|\bigr)_+\,d\theta
   \le1+|\sin\gamma|. \label{eq:support}
\end{align}
We verify the last step explicitly.
By periodicity and reflection, the integral depends only on
\(\eta=\dist(\gamma,\pi\Z)\in[0,\pi/2]\).
For \(\eta>0\), put \(h=\eta/2\). The identity
\[
  \cos^2(\theta-\eta)-\cos^2\theta
  =\sin\eta\,\sin(2\theta-\eta)
\]
shows that the difference is positive precisely on
\((h,\pi/2+h)\). Integrating on that interval gives
\[
  \int_0^\pi
  \bigl(|\cos(\theta-\eta)|-|\cos\theta|\bigr)_+\,d\theta
  =2(\sin h+\cos h-1)
  \le2\sin h\cos h=\sin\eta.
\]
The inequality is equivalent to
\((1-\sin h)(1-\cos h)\ge0\).
When \(\eta=0\), the integral is zero. Since
\(\sin\eta=|\sin\gamma|\), this proves~\eqref{eq:support}.

Let \(q\) be the point of \([-u,u]\) closest to \(R(\sigma)\).
There is nothing to prove if \(R(\sigma)=q\).
Otherwise take \(w=(R(\sigma)-q)/\norm{R(\sigma)-q}_2\).
The closest-point condition gives
\(w\cdot(z-q)\le0\) for every \(z\in[-u,u]\), and hence
\[
  w\cdot q=\max_{z\in[-u,u]}w\cdot z=|w\cdot u|.
\]
Equation~\eqref{eq:support}, applied to this \(w\), now yields
\[
  \norm{R(\sigma)-q}_2
  =w\cdot R(\sigma)-w\cdot q\le1.
\]

At height \(B\), the closed unit neighborhood of the segment
\([-u,u]\) consists of the points satisfying~\eqref{eq:location}.
On the other hand,
\[
  \min_{\delta\in\signs}\norm{R(\sigma)+\delta u}_2^2
  =(1-|A|)^2+B^2.
\]
For \(|B|\le1\), this is at most one exactly when
\[
  1-\sqrt{1-B^2}\le |A|\le1+\sqrt{1-B^2}.
\]
The upper bound already holds by~\eqref{eq:location}, leaving
precisely~\eqref{eq:admissible}.
\end{proof}

Figure~\ref{fig:completion} illustrates the completion condition.

\begin{figure}[t]
  \centering
  \begin{tikzpicture}[scale=1.08,>=Latex]
    \fill[black!8]
      (-1,1) -- (1,1) arc[start angle=90,end angle=-90,radius=1]
      -- (-1,-1) arc[start angle=270,end angle=90,radius=1] -- cycle;
    \fill[white] (-1,0) circle[radius=1];
    \fill[white] (1,0) circle[radius=1];
    \draw[black!45] (-1,1) -- (1,1);
    \draw[black!45] (-1,-1) -- (1,-1);
    \draw (-1,0) circle[radius=1];
    \draw (1,0) circle[radius=1];
    \fill (-1,0) circle[radius=0.025] node[below=4pt] {\(-u\)};
    \fill (1,0) circle[radius=0.025] node[below=4pt] {\(u\)};
    \draw[dashed,black!55] (-2.18,0.72) -- (2.18,0.72)
      node[right] {\(B=b\)};
    \pgfmathsetmacro{\gap}{1-sqrt(1-0.72*0.72)}
    \draw[<->,thick] (-\gap,0.72) -- (\gap,0.72);
    \node at (0,1.27) {\(2f(b)\)};
    \draw[black!55] (0,1.12) -- (0,0.83);
  \end{tikzpicture}
  \caption{Every paired sum lies in the convex hull of the two closed
  unit disks centered at \(-u\) and \(u\). Admissible sums lie in their
  union. At height \(b\), the open gap between the disks has width
  \(2f(b)\).}
  \label{fig:completion}
\end{figure}

Lemma~\ref{lem:location} identifies the horizontal displacement needed
to complete a paired sum. We next bound the horizontal displacement
obtained by changing selected chord signs from \(-1\) to \(+1\),
when those chords have vertical components of the same sign.

For each chord, define the nonnegative weights
\[
  a_j=\int_{I_j}\sin\theta\,d\theta,\qquad
  b_j=\left|\int_{I_j}\cos\theta\,d\theta\right|.
\]
Partition the indices into classes \(P,N\) so that
\[
  d_j=(-a_j,b_j)\quad(j\in P),\qquad
  d_j=(-a_j,-b_j)\quad(j\in N).
\]
An index with \(b_j=0\) may be assigned to either class.
For a set \(J\) of chord indices, put
\[
  a(J)=\sum_{j\in J}a_j,\qquad b(J)=\sum_{j\in J}b_j.
\]

\begin{lemma}[Displacement of a subfamily]\label{lem:subfamily}
If \(J\subseteq P\) or \(J\subseteq N\), then
\begin{equation}\label{eq:subfamily}
  0\le b(J)\le\frac12,\qquad 2a(J)\ge f(2b(J)).
\end{equation}
\end{lemma}

\begin{proof}
Suppose first that \(J\subseteq P\). Set
\[
  T=\left(\bigcup_{j\in J}I_j\right)\cap[0,\pi/2],
  \qquad
  b'=\int_T\cos\theta\,d\theta,\qquad
  a'=\int_T\sin\theta\,d\theta.
\]
On the omitted parts of the intervals, the cosine is nonpositive
and the sine is nonnegative. Since all chords in \(J\) have
nonnegative vertical component, it follows that
\[
  0\le b(J)\le b',\qquad a(J)\ge a'.
\]
By~\eqref{eq:kernel}, \(b'\le1/2\).
For any \(\gamma\in[0,\pi/2]\), the function
\(\sin(\gamma-\theta)\) is nonpositive on \([\gamma,\pi/2]\)
and is nonnegative and nonincreasing on \([0,\gamma]\).
Thus
\begin{align*}
  b'\sin\gamma-a'\cos\gamma
  &=\int_T\sin(\gamma-\theta)\,d\theta\\
  &\le\int_{T\cap[0,\gamma]}\sin(\gamma-\theta)\,d\theta\\
  &\le\int_{E\cap[0,\gamma]}\sin(\gamma-\theta)\,d\theta\\
  &\le\frac12\int_0^\gamma\sin(\gamma-\theta)\,d\theta
   =\frac12(1-\cos\gamma).
\end{align*}
If \(2a'\ge1\), then \(2a'\ge f(2b')\) because \(f\le1\).
Otherwise \(2b'\) and \(1-2a'\) are nonnegative, and the preceding
inequality becomes
\[
  2b'\sin\gamma+(1-2a')\cos\gamma\le1
  \qquad(0\le\gamma\le\pi/2).
\]
Taking the maximum over the first quadrant gives
\[
  (2b')^2+(1-2a')^2\le1,
\]
so again \(2a'\ge f(2b')\).
Monotonicity of \(f\) on \([0,1]\) yields
\[
  2a(J)\ge2a'\ge f(2b')\ge f(2b(J)).
\]
For \(J\subseteq N\), reflect the intervals by
\(\theta\mapsto\pi-\theta\). This preserves the sine, reverses the
cosine, and preserves the weighted integral bound in
Lemma~\ref{lem:prefix}. The same argument applies.
\end{proof}

\section{Counting admissible signings}\label{sec:counting}

We now use the geometric bounds to show that at least half of the
paired signings are admissible. Within each class \(P\) or \(N\),
both weighted sums \(\sum_j a_j\sigma_j\) and
\(\sum_j b_j\sigma_j\) are nondecreasing in every sign, under the
order \(-1<1\). The first sum is the negative horizontal coordinate
of the class contribution. The second is its vertical coordinate
for \(P\), and the negative of that coordinate for \(N\).
The following matching lemma pairs signings in this order while
making their \(b\)-weighted sums straddle zero.

\begin{lemma}[Monotone matching]\label{lem:matching}
Let \(k\ge1\), let \(b_1,\ldots,b_k\ge0\), and define
\[
  W(\sigma)=\sum_{i=1}^k b_i\sigma_i
  \qquad(\sigma\in\signs^k).
\]
The cube \(\signs^k\) has a partition into pairs
\((\sigma^-,\sigma^+)\) such that
\[
  \sigma^-\le\sigma^+\ \text{coordinatewise},
  \qquad W(\sigma^-)\le0\le W(\sigma^+).
\]
\end{lemma}

\begin{proof}
Let \(H\) consist of the signings with \(W(\sigma)>0\), together with
those for which \(W(\sigma)=0\) and \(\sigma_k=+1\).
Since \(W\) is nondecreasing in each coordinate, \(H\) is increasing.
Negation exchanges \(H\) with its complement \(L\), so
\(|H|=|L|=2^{k-1}\).

Form a bipartite graph with parts \(L,H\), joining \(\ell\in L\)
to \(h\in H\) whenever \(\ell\le h\).
For \(S\subseteq L\), let \(U\) be its upward closure in the whole
cube. Its neighbor set is \(N(S)=U\cap H\).
Applying Lemma~\ref{lem:harris} to \(U,H\) gives
\[
  |U\cap H|\ge\frac{|U|}{2},
  \qquad
  |U\setminus H|=|U|-|U\cap H|\le\frac{|U|}{2}.
\]
Since \(S\subseteq U\setminus H\), we have
\[
  |N(S)|\ge\frac{|U|}{2}\ge|U\setminus H|\ge|S|.
\]
Theorem~\ref{thm:hall} therefore supplies a perfect matching.
Every matched pair has the asserted coordinate order, and its
weighted sums have the required signs by the definitions of \(L,H\).
\end{proof}

Apply Lemma~\ref{lem:matching} separately to each nonempty class.
For one matched pair, let \(J\) be the set of coordinates that change.
Every change is from \(-1\) to \(1\). Set
\[
  t=b(J),\qquad h=a(J).
\]
For suitable real numbers \(c,d\), the two values of the
\(b\)-weighted sum are \(c-t,c+t\), and the two values of the
\(a\)-weighted sum are \(d-h,d+h\). The matching condition and
Lemma~\ref{lem:subfamily} give
\begin{equation}\label{eq:pair-parameters}
  0\le t\le\frac12,\qquad |c|\le t,\qquad 2h\ge f(2t).
\end{equation}
If a class is empty, give it one auxiliary sign with weights
\(a=b=0\). The two auxiliary sign choices form a matched pair with
\(t=h=c=d=0\). Introducing this sign duplicates every original
paired signing equally.

\begin{proposition}[Universal lower bound]\label{prop:lower}
For the pairing of Section~\ref{sec:geometry}, at least \(2^{m-1}\)
of the \(2^m\) paired signings are admissible.
Consequently, every indexed family of \(2m+1\) planar unit vectors,
with \(m\ge1\), satisfies
\[
  G(V)\ge2^{m-1}.
\]
\end{proposition}

\begin{proof}
Take one matched pair in \(P\) and one in \(N\).
Their four combinations are indexed by \(x,y\in\signs\), with
\(+1\) denoting the upper endpoint of the corresponding matched pair.
Write \(t_P,h_P,c_P,d_P\) and \(t_N,h_N,c_N,d_N\) for the
parameters in~\eqref{eq:pair-parameters}.
The four paired sums have coordinates \((-A_{xy},B_{xy})\), where
\begin{equation*}
  \begin{aligned}
    A_{xy}&=A_0+xh_P+yh_N,\\
    B_{xy}&=B_0+xt_P-yt_N,
  \end{aligned}
  \qquad
  A_0=d_P+d_N,\quad B_0=c_P-c_N.
\end{equation*}
In particular, \(|B_0|\le t_P+t_N\).
All four vertical coordinates belong to \([-1,1]\) by
Lemma~\ref{lem:location}.

Call a combination \emph{bad} if it is not admissible.
By~\eqref{eq:admissible}, two bad combinations with coordinates
\((-A,B)\) and \((-\widetilde A,\widetilde B)\) must satisfy
\begin{equation}\label{eq:two-bad}
  |A-\widetilde A|
  \le |A|+|\widetilde A|
  <f(B)+f(\widetilde B).
\end{equation}
We will exclude pairs of bad combinations by bounding the right
side by their horizontal separation.

First consider the diagonal choices \((+,+)\) and \((-,-)\).
Put \(s=t_P+t_N\) and \(t=t_P-t_N\).
The function \(z\mapsto f(z+t)+f(z-t)\) is even and convex.
It is defined throughout \([-s,s]\), because
\[
  s+|t|=2\max\{t_P,t_N\}\le1.
\]
Since \(|B_0|\le s\), convexity and~\eqref{eq:pair-parameters}
give
\begin{align*}
  f(B_0+t)+f(B_0-t)
  &\le f(s+t)+f(s-t)\\
  &=f(2t_P)+f(2t_N)\\
  &\le2(h_P+h_N).
\end{align*}
The last quantity is their horizontal separation, so
\eqref{eq:two-bad} shows that these two choices cannot both be bad.

Next view the four choices \((x,y)\) as the vertices of a square.
An edge that changes only class \(i\in\{P,N\}\) has horizontal
separation \(2h_i\) and vertical coordinates \(z-t_i,z+t_i\)
for some midpoint \(z\).
Whenever \(|z|\le t_i\), evenness and convexity imply
\begin{equation}\label{eq:edge}
  f(z+t_i)+f(z-t_i)
  \le f(2t_i)+f(0)\le2h_i.
\end{equation}
All arguments lie in \([-1,1]\) since \(2t_i\le1\).
The endpoints of such an edge cannot both be bad.

At \((+,+)\), at least one incident edge satisfies the midpoint
condition in~\eqref{eq:edge}. Indeed, the two possible conditions are
\[
  |B_0+t_P|\le t_N
  \quad\text{and}\quad
  |B_0-t_N|\le t_P.
\]
Their respective ranges for \(B_0\) are
\[
  [-s,t_N-t_P]
  \quad\text{and}\quad
  [t_N-t_P,s],
\]
which cover the permitted interval \([-s,s]\).
Replacing \(B_0\) by \(-B_0\) proves the same assertion at
\((-,-)\).

If both \((+,-)\) and \((-,+)\) are bad, the incident-edge
argument forces both \((+,+)\) and \((-,-)\) to be admissible.
If at least one of \((+,-)\) and \((-,+)\) is admissible,
the diagonal argument supplies a second admissible choice.
Thus every four-combination block contains at least two admissible
signings.

Products of matched pairs partition the paired signings, with equal
duplication if an auxiliary sign was added. Hence at least half of
the original \(2^m\) paired signings are admissible.
For each of them, choose one successful anchor sign.
The chord sign \(\sigma_j\) assigns the signs
\((-\sigma_j,\sigma_j)\) to the two indexed endpoints of pair \(j\).
Different paired signings therefore give different complete indexed
signings, even when a chord is zero or two sums coincide.
Undoing the initial rotations, reorderings, and sign changes preserves
this count, proving the lower bound for the original family.
\end{proof}

\section{An extremal family of rational unit vectors}\label{sec:sharpness}

We construct a family attaining Proposition~\ref{prop:lower}.
The construction uses repeated pairs at separated scales, as in
Hollom and Sorkin~\cite[Theorem~1.4]{HollomSorkin2026}.
Here a five-vector initial configuration fixes the exact count,
and a rational parametrization reduces every relevant norm comparison
to the sign of an integer.

For an integer list \(\lambda=(\lambda_1,\ldots,\lambda_n)\) and
a signing \(\varepsilon\in\signs^n\), define
\begin{equation*}
% \label{eq:quadratic}
  Q_\lambda(\varepsilon)
  =\left(\sum_{i=1}^n\varepsilon_i\lambda_i\right)^2
   -\sum_{i=1}^n\varepsilon_i\lambda_i^2.
\end{equation*}
We shall control this expression on the layer
\[
  \mathcal L_n
  =\left\{\varepsilon\in\signs^n:
           \sum_{i=1}^n\varepsilon_i=1\right\}.
\]
Provided \(Q_\lambda\) is nonzero on this layer,
Lemma~\ref{lem:rational} will realize its sign as the sign of the
squared norm of the corresponding vector sum minus one.
Negative values will therefore identify exactly the successful
signings on \(\mathcal L_n\), and sign reversal will supply the
corresponding signings with total sign \(-1\).

\begin{lemma}[Integer parameters]\label{lem:integer}
For every odd \(n\ge5\), there is an integer list
\(\lambda=(\lambda_1,\ldots,\lambda_n)\) such that
\(Q_\lambda\) has no zeros on \(\mathcal L_n\) and
\[
  \#\{\varepsilon\in\mathcal L_n:Q_\lambda(\varepsilon)<0\}
  =2^{(n-5)/2}.
\]
\end{lemma}

\begin{proof}
For \(n=5\), take
\[
  \lambda=(-4,-3,0,3,4).
\]
A signing in \(\mathcal L_5\) is determined by its two negatively
signed entries, say \(b,c\).
The entries sum to zero and their squares sum to \(50\), so
\[
  Q_\lambda=4(b+c)^2+2(b^2+c^2)-50.
\]
If one entry is zero and the other is \(z\), then
\(Q_\lambda=6z^2-50>0\), since \(|z|\in\{3,4\}\).
If their magnitudes are \(3\) and \(4\), then
\(Q_\lambda=4(b+c)^2>0\).
The remaining pairs \((-3,3)\) and \((-4,4)\) give
\(-14\) and \(14\), respectively.
Thus exactly one signing has \(Q_\lambda<0\), and no signing
in \(\mathcal L_5\) has \(Q_\lambda=0\).

Suppose now that a list \(\lambda\) has the required properties.
Let \(T=\sum_i|\lambda_i|\), which is positive for the initial
list and remains positive under the construction.
Append the two entries \(M,M\), where \(M=3T\).
For a signing of the enlarged list whose total sign is one,
let \(c\in\{-2,0,2\}\) be the sum of the two new signs, and put
\[
  L_1=\sum_i\varepsilon_i\lambda_i,\qquad
  L_2=\sum_i\varepsilon_i\lambda_i^2
\]
for the old entries. The new quadratic expression is
\begin{equation*}
% \label{eq:extension}
  Q_{\mathrm{new}}
  =(c^2-c)M^2+2cML_1+L_1^2-L_2.
\end{equation*}
The bounds
\[
  |L_1|\le T,\qquad
  |L_2|\le\sum_i\lambda_i^2\le T^2
\]
hold for every choice of the old signs, regardless of their total.
Consequently, if \(c=\pm2\), then
\[
  Q_{\mathrm{new}}
  \ge2M^2-4MT-T^2=5T^2>0.
\]
If \(c=0\), the old signs belong to \(\mathcal L_n\), and
\(Q_{\mathrm{new}}=Q_\lambda\).
There are exactly two choices of opposite signs for the new pair.
Thus appending \(M,M\) doubles the number of signings on the
total-sign-one layer for which the quadratic expression is negative,
and introduces no zeros.
Induction proves the result.
\end{proof}

\begin{lemma}[Rational realization]\label{lem:rational}
Let \(n\) be odd, and let \(\lambda_1,\ldots,\lambda_n\) be integers
with \(K=\max_i|\lambda_i|\ge1\).
Suppose that \(Q_\lambda(\varepsilon)\ne0\) for every
\(\varepsilon\in\mathcal L_n\). Set
\begin{equation}\label{eq:rational}
  \tau=\frac1{4nK^2},
  \qquad
  v_i=
  \left(
    \frac{1-\tau^2\lambda_i^2}{1+\tau^2\lambda_i^2},
    \frac{2\tau\lambda_i}{1+\tau^2\lambda_i^2}
  \right).
\end{equation}
Then \(V=(v_1,\ldots,v_n)\) is a family of rational unit vectors,
no signed sum has norm one, and
\[
  G(V)=2\,\#\{\varepsilon\in\mathcal L_n:
                         Q_\lambda(\varepsilon)<0\}.
\]
\end{lemma}

\begin{proof}
Rationality follows from~\eqref{eq:rational}, and the identity
\((1-x^2)^2+4x^2=(1+x^2)^2\) gives \(\norm{v_i}_2=1\).
For an arbitrary signing \(\varepsilon\), let
\[
  s=\sum_i\varepsilon_i,\qquad
  L_1=\sum_i\varepsilon_i\lambda_i,\qquad
  L_2=\sum_i\varepsilon_i\lambda_i^2,
\]
and define the corresponding weighted sums
\[
  W_1=\sum_i\frac{\varepsilon_i\lambda_i}
                         {1+\tau^2\lambda_i^2},
  \qquad
  W_2=\sum_i\frac{\varepsilon_i\lambda_i^2}
                         {1+\tau^2\lambda_i^2}.
\]
The vector sum \(S=\sum_i\varepsilon_iv_i\) is
\[
  S=(s-2\tau^2W_2,\ 2\tau W_1).
\]
If \(|s|\ge3\), the first coordinate \(S_x\) of \(S\) satisfies
\[
  |S_x|\ge3-2\tau^2nK^2
        =3-\frac1{8nK^2}>1.
\]
Thus all such signings lie strictly outside the unit disk.

Suppose next that \(s=1\). We have the exact identity
\begin{equation}\label{eq:norm-comparison}
  \frac{\norm{S}_2^2-1}{4\tau^2}
  =W_1^2-W_2+\tau^2W_2^2.
\end{equation}
We compare its right side with the nonzero integer
\(Q_\lambda=L_1^2-L_2\).
The denominators in the definitions of \(W_1,W_2\) give
\[
  |W_1-L_1|\le n\tau^2K^3,\qquad
  |W_2-L_2|\le n\tau^2K^4,
\]
and also
\[
  |W_1|,|L_1|\le nK,\qquad |W_2|\le nK^2.
\]
It follows that
\begin{align*}
  \left|W_1^2-W_2+\tau^2W_2^2-Q_\lambda\right|
  &\le |W_1-L_1|\,|W_1+L_1|
       +|W_2-L_2|+\tau^2W_2^2\\
  &\le(3n^2+n)\tau^2K^4\\
  &\le4n^2\tau^2K^4=\frac14.
\end{align*}
Since \(|Q_\lambda|\ge1\), equation~\eqref{eq:norm-comparison}
shows that \(\norm{S}_2^2-1\) has the same sign as
\(Q_\lambda\), and is never zero.

Negation bijectively maps the layer \(s=1\) to the layer \(s=-1\)
and preserves the norm of the signed sum.
As \(n\) is odd, every signing lies in one of the cases
\(s=1\), \(s=-1\), or \(|s|\ge3\).
This proves both the count and the absence of boundary sums.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Write \(n=2m+1\ge5\).
Proposition~\ref{prop:lower} gives \(G(V)\ge2^{m-1}\) for every
indexed family of \(n\) unit vectors.
Lemmas~\ref{lem:integer} and~\ref{lem:rational} give a rational
family with no boundary signed sums and with
\[
  G(V)=2\cdot2^{(n-5)/2}=2^{m-1}.
\]
Dividing by the total number \(2^n=2^{2m+1}\) of signings yields
\[
  p_n(1)=2^{-m-2}=2^{-(n+3)/2}.
  \qedhere
\]
\end{proof}

The extremal directions may also be chosen pairwise distinct.
The parameters in~\eqref{eq:rational} satisfy
\(|\tau\lambda_i|\le1/(4nK)<1\).
All finitely many norm
comparisons with one are strict, so they remain unchanged under
sufficiently small perturbations of the parameters
\(\tau\lambda_i\).
Choose distinct nearby rational parameters in \((-1,1)\).
The rational parametrization
\[
  t\longmapsto
  \left(\frac{1-t^2}{1+t^2},\frac{2t}{1+t^2}\right)
\]
is injective on this interval and takes values in the open right
semicircle. The perturbed family therefore has distinct rational
directions and the same value of \(G(V)\).

We finish by determining the remaining values of \(p_n(1)\).
For \(n=1\), both signed sums have norm one, so \(p_1(1)=1\).
For \(n=3\), Proposition~\ref{prop:lower} gives \(G(V)\ge1\).
Global sign reversal pairs distinct successful signings, so in fact
\(G(V)\ge2\).
Three unit vectors at angles \(0,2\pi/3,4\pi/3\) have zero sum;
the two constant signings give zero, while every other signing has
norm two. Hence \(p_3(1)=1/4\).
Finally, for positive even \(n\), take \(n-1\) copies of \((1,0)\)
and one copy of \((0,1)\).
Every signed sum has an odd integer as its first coordinate and
\(\pm1\) as its second coordinate, and thus has squared norm at
least two. Therefore \(p_n(1)=0\).

\section{AI Disclosure}
The proofs were developed by multiple AI systems, including GPT-6 Astra and GPT-6.2 Astra. The author takes full responsibility for the correctness of all results in this paper. The author will revise the presentation and proofs later.

\bibliographystyle{amsplain}
\bibliography{citations}

\end{document}